%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\A}{\mathcal A}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\supp}{\operatorname{supp}}

\title[Additive quadruples in translated annuli]{Additive quadruples in translated thin lattice annuli}
\author{Y. T. Miah}
\date{26 December 2026}
\hypersetup{pdftitle={Additive quadruples in translated thin lattice annuli},pdfauthor={Y. T. Miah}}
\begin{document}
\begin{abstract}
On a circle a nonzero displacement can occur for at most two ordered
pairs of points. We quantify how this multiplicity grows when the
circle is thickened to an annulus of lattice points. Fix $C,\tau>0$.
In the shell $\bigl||n-z|^2-R^2\bigr|\le CH$, $n\in\Z^2$,
let $M_k$ count ordered pairs with displacement $k$ whose squared radii
differ by at most $\tau W$. For $1\le W\le H\le R$, put
$P=\sum_{k\ne0}M_k$. We prove
\[
 \sum_{k\ne0}M_k^2\ll_{C,\tau}
 P+HW+H\log(2H)+(HW/R)^2\log(2W).
\]
This counts additive quadruples at each prescribed center $z\in\R^2$,
with the same bound for two independently restricted sets of endpoints
and their actual pair count $P$. The weighted estimate implied by
Bourgain, Burq and Zworski's annular restriction bound instead uses
$W$ and a coefficient norm in place of this pair count.
For the full shell the order is $HW+(HW/R)^2\log(2W)$ uniformly in $z$
when $W\ge R^{2/3}$ and $H\ge A_C R^{2/3}$ for a sufficiently large
constant $A_C$. At the origin, when $H\asymp R$, the order is
$RW+R\log R+W^2\log(2W)$ for every $1\le W\le H$.
These are unsigned counts; in an application to signed sine sums
they control the nonconstant Fourier terms, not the signed constant
term.
\end{abstract}
\maketitle
\input{sections/introduction}
\input{sections/geometry}
\input{sections/binenergy}
\input{sections/weighted}
\input{sections/shear}
\input{sections/maximal}
\input{sections/finite}
\input{sections/poisson}
\input{sections/lower}
\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used
in further literature review and revision.
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}

For a finite set of lattice points, its additive energy counts pairs
of pairs with the same displacement. Points in a thin annulus have
additional geometric structure, but a near-diameter displacement can
have many representations. Keeping the first pair count separate
allows that concentration to be measured without an arithmetic
assumption on the center.

Fix constants $C>0$ and $\tau>0$. For $z\in\R^2$, $R\ge2$ and
$1\le W\le H\le R$, put
\begin{align*}
 q_z(n)&=|n-z|^2,\\
 \A&=\{n\in\Z^2:|q_z(n)-R^2|\le CH\},\\
 M_k&=\#\{(n,m)\in\A^2:n-m=k,\ |q_z(n)-q_z(m)|\le\tau W\},\\
 P&=\sum_{k\ne0}M_k.
\end{align*}
The pairs are ordered. We also allow independent restrictions
$n\in\A_1$, $m\in\A_2$ for any two subsets of $\A$, using $M_k,P$
for the resulting restricted counts. Put
\[
  \mathcal B_R(H,W)=HW+H\log(2H)+(HW/R)^2\log(2W).
\]
Constants in the following theorem may depend
on $C$ and $\tau$, but not on the real center or the three scales.

\begin{theorem}\label{thm:count}
For the above parameters,
\begin{equation}\label{eq:maincount}
 \sum_{k\in\Z^2\setminus\{0\}}M_k^2
       \ll_{C,\tau} P+\mathcal B_R(H,W).
\end{equation}
\end{theorem}

Thus $O(P+HW)$ suffices throughout the range
\[
         \log(2H)\ll W,\qquad HW\log(2W)\ll R^2.
\]
This includes $W=H^a$ for fixed $0<a<1$, and $W=H=R^a$ for fixed
$0<a<1$. A logarithmic term is necessary at $W=H=R$ for the full shell.
At the opposite endpoint $W=1$, $H=R$, reflection in a coordinate
axis gives a common restricted set with $P=o(R)$ but second moment of
order $R\log R$ (Proposition~\ref{prop:reflection}).
Except where two restrictions are specified, let
$\A_1=\A_2=\A$.

To see the role of radial thickness, first put all the points on a
single circle. For a fixed $k\ne0$, the condition that $n$ and $n-k$
lie on that circle gives $2(n-z)\cdot k=|k|^2$. Its line meets the
circle in at most two points, so $M_k^2\le2M_k$ for every displacement.
This elementary geometry underlies the classical circle
$L^4$ inequality of Zygmund~\cite[Theorem~1, (1.2)--(1.4)]{Zygmund}.
His \S3, Remark~(a), identifies the bound on directed chords as the
only special property of the circle used there; it therefore applies
to a circle with any real center. See also the earlier work of Cooke
\cite{Cooke}. An annulus replaces the
line by a strip and the circle by a band. Near a diameter, the
intersection can contain many lattice points even when the band is
thin; a bound for the maximum $M_k$ loses precisely the information
which \eqref{eq:maincount} retains.

There is no center-uniform bound by the second term alone in
\eqref{eq:maincount}. Take $z=0$, $C=1/4$, $H=W=1$ and $R=5^j$.
Then $\A$ is exactly the integral circle of squared radius $5^{2j}$,
and $A=|\A|=4(2j+1)$ by the two-squares formula. All ordered
distinct-site pairs count, so $P=A(A-1)$. For nonzero displacement
each pair $(n,m)$ is accompanied by $(-m,-n)$, a different pair
unless $m=-n$; the line--circle bound above ensures there are no
others. There are exactly $A$ singleton diametrical displacements,
hence $\sum_{k\ne0}M_k^2=2P-A$. This example does not test the
optimal logarithmic loss in $H$.

The tolerance multiplier $\tau$ is useful at endpoints: taking
$W=H$ and $\tau=2C$ admits every pair in the annulus. Define
\[
 E(\A)=\#\{(n,m,n',m')\in\A^4:n-m=n'-m'\}.
\]

\begin{corollary}\label{cor:energy}
Uniformly for every real center,
\begin{equation}\label{eq:fullenergy}
 E(\A)\ll_C |\A|^2+H^2\log(2H).
\end{equation}
At the origin, for each $\epsilon>0$,
\begin{equation}\label{eq:origin}
 \sum_{k\ne0}M_k^2\ll_{C,\tau,\epsilon}HW R^\epsilon,
 \qquad E(\A)\ll_{C,\epsilon}H^2R^\epsilon.
\end{equation}
\end{corollary}

\begin{proof}
For the full count, the term at $k=0$ is $|\A|^2$, while the first
moment at nonzero $k$ is at most $|\A|^2$. Apply
Theorem~\ref{thm:count} with the tolerance just described. At $z=0$,
the squared lengths are integers of size $O_C(R^2)$. The elementary
bound $r_2(j)\ll_\epsilon (1+j)^\epsilon$ for the number of
representations as two squares gives
\[
 |\A|\ll_{C,\epsilon}HR^\epsilon,
 \qquad P\ll_{C,\tau,\epsilon}HW R^\epsilon.
\]
Indeed there are $O_C(H)$ possible first labels and $O_\tau(W)$
possible differences; sum $r_2(j)r_2(j-h)$ and reduce the internal
exponent. For large $R$ the labels are positive; bounded $R$ is
absorbed in the constants. Substitution in \eqref{eq:maincount}
proves \eqref{eq:origin}.
\end{proof}

We use normalized Lebesgue measure on $\T^2=\R^2/\Z^2$ and write
$e(t)=\exp(2\pi i t)$. By orthogonality, \eqref{eq:fullenergy} is also
an upper bound for
\[
 \int_{\T^2}\left|\sum_{n\in\A}a_n e(n\cdot\alpha)\right|^4\dd\alpha
 \qquad (|a_n|\le1).
\]
The center is fixed in this integral; $\alpha$ is a Fourier
variable, not a random choice of $z$. Colzani, Gariboldi and
Gigante~\cite[Theorem~1.1]{CGG} instead estimate the variance of the
number of points by integrating over the translates of an annulus.
In the fixed-area regime Cheng, Lebowitz and Major
\cite[Theorem (1.2)--(1.3) and (2.1)--(2.2)]{CLM} already determine
the asymptotic mean of the unrestricted off-diagonal pair count
under a uniform random center. In fact this implies
$\int_{\T^2}P(z)\,\mathrm dz\ll_{C,\tau} HW$ in the whole two-width
range: the occupancy of any unit squared-radius bin has bounded
second moment by the same fixed-area theorem. Only $O_{C,\tau}(HW)$
ordered bin pairs can contribute; Cauchy--Schwarz bounds their
mean occupancy products. This is a first moment over centers, not
the equal-displacement second moment at a prescribed center.

The term $P$ in \eqref{eq:maincount} is retained for arbitrary $z$.
The same elementary two-squares argument used at the origin controls
$P$ for a \emph{fixed rational} center, with a denominator-dependent
constant. Indeed, if $z=a/q$ with $a\in\Z^2$, the integral labels
$|qn-a|^2$ are all congruent to $|a|^2$ modulo $q$. There are
$O_C(1+qH)$ first labels and $O_\tau(1+qW)$ possible label differences;
each label has at most $r_2(j)$ preimages. For polynomial $H$, Proposition~\ref{prop:origin-sharp} replaces
this divisor loss by $P\ll H(W+\log R)$; at $z=0$, $H\asymp R$
it determines the full second-moment order also at small gaps.
Neither bound is denominator-independent for general translates.
There is, however, an elementary uniform estimate for wider windows.
A squared-radius window of length $T$, centered at $r^2\asymp R^2$
with $1\le T\ll R$, contains $O(T+R/\sqrt T)$ sites of any
translate: use a smooth nonnegative majorant in
Lemma~\ref{lem:poisson} with $\psi=1$. Translating the spatial shell
only multiplies each dual coefficient by a phase, leaving the
absolute error unchanged. Fixed factors in the widths may be
absorbed in the test. Counting the first site in the $H$ window and
its partner in its $O_\tau(W)$ window gives
\[
 P\ll_{C,\tau}(H+R/\sqrt H)(W+R/\sqrt W).
\]
In particular $P\ll_{C,\tau} HW$ uniformly for $W\ge R^{2/3}$.
This is a first-moment bound, not an estimate of the squared
multiplicities; it is stated to delimit where retaining $P$ matters.

For full shells, Proposition~\ref{prop:binenergy} matches the
upper bound in the two-width regime $W\ge R^{2/3}$,
$H\ge A_C R^{2/3}$, using the angular Bessel average of pairs
from the same radial bin. Its lower estimate does not apply to
arbitrary independent site restrictions.

\subsection{The weighted estimate and earlier work}
A related coefficient estimate is
\begin{equation}\label{eq:weightedintro}
 \sum_k\left(\sum_{\substack{n-m=k\\n,m\in\A\\
                    |q_z(n)-q_z(m)|\le W}}|a_na_m|\right)^2
       \ll_C \sqrt W\left(\sum_n|a_n|^2\right)^2.
\end{equation}
Its exponent is sharp. This estimate is already implied by the
annular $L^2\to L^4$ argument of Bourgain, Burq and Zworski
\cite[Proposition~2.4 and Lemma~2.5]{BBZ}. Their proof applies after
translation of the geometric caps; subdivision into adjacent
squared-radius windows then gives the separate $W$ restriction.
Section~\ref{sec:weighted} supplies both that deduction and a direct
counting proof. The information retained in \eqref{eq:maincount}
is different: it charges the actual pair count and the two widths
before taking an unrestricted coefficient norm.

Demeter and Germain \cite[Theorems~1.3--1.4]{DG} study spectral
projectors and their convolution kernels on the two-dimensional
torus; our numbered citations to their paper refer to the second
preprint version. With radial width $\delta\asymp H/R$ and frequency $\lambda=R$,
their fourth-moment kernel estimate gives the origin-centered scale
$H^2R^\epsilon$ in each fixed power window. Combining it with the
elementary divisor bound for smaller windows gives the same scale for
every $1\le H\le R$; see Section~\ref{sec:weighted}.
Thus the unrestricted origin bound in~\eqref{eq:origin} is not a
new estimate. Their cap argument
also gives the no-logarithm off-zero estimate $O(P+HW)$ for real
centers when $H\ll R^{2/3}$ and $W$ is a fixed positive fraction of
$H$. We state the precise overlap in
Section~\ref{sec:weighted}; the main count keeps both displacement
and squared-radius restrictions.

Pezzi~\cite[Theorem~1.3]{Pezzi} obtains a sharp spectral projection estimate at the
critical exponent $2(n+1)/(n-1)$ for power-sized windows on general
flat tori. In two dimensions that exponent is six. Such an operator
bound measures an entire frequency window; the quantity in
\eqref{eq:maincount} fixes a displacement and imposes a second window
on the difference of the two squared radii before summation.

The intersection of two annuli also appears in Kurlberg and
Uebersch\"ar \cite[arXiv version, \S3.2]{KU}. In the separated
configuration, their geometry isolates the two natural pairings.
Our lower bounds arrange separation of both the sum and the
difference of the selected sites, and check every competing pair
with a surviving multiplier. No assertion about a generic pair
follows from separation of its difference alone.

\subsection{Signed observations}
The remaining sections apply the count to a sine observation whose
shear parameter is the ordinary linear phase $e(n\cdot\alpha)$.
Its constant coefficient is exactly a prescribed signed shell sum.
Theorem~\ref{thm:shear} bounds the remaining coefficients for a fixed
vertical center anywhere on the real line. The maximal version in
Theorem~\ref{thm:maximal} permits sharp cuts after the shear is chosen
and permits vertical centers in a fixed multiple of the observation
scale. Section~\ref{sec:finite} gives a finite averaging alternative
at the origin, with one denominator valid even for lists and common
phases chosen after that denominator.

The signed lower bounds in Theorem~\ref{thm:lower} concern only the
nonconstant error. They require $z=0$,
$R^{131/208+\eta}\le H\le R$ and $1\le W\le H$. Over the full range
there is some vertical center after a generic choice of the height
parameter. A lower bound simultaneous on a bounded interval of
centers holds under the additional small-width alternatives stated
there. Huxley's disk discrepancy estimate supplies the count in a global sign
interval for the narrower annuli. The proof uses a sign interval of the actual test, rather
than assigning positive coefficients to selected sites and discarding
the rest. These estimates leave the original signed constant
coefficient to be estimated separately.

%% file: sections/geometry.tex
\section{Counting pairs by their midpoints}\label{sec:geometry}

All constants in this section may depend on $C,\tau$.
Only admitted pairs are counted; in particular neither site set has
to be the full annulus. Disks of radius $1/3$ about sites of any
translate of $\Z^2$ are disjoint. We use this packing fact below;
it disposes also of bounded $R$, so take $R$ sufficiently large.
For a nonzero displacement $k$ set $K=|k|$, $h=H/R$, and let
$x=n-k/2-z$ be the midpoint relative to the center. By taking the
average and the difference of the squared lengths of the two sites,
\begin{equation}\label{eq:midpoint}
 |x|^2=R^2-K^2/4+O(H),\qquad |x\cdot k|\le\tau W/2.
\end{equation}
For fixed $k$, the eligible midpoints belong to one translated lattice
and each gives a unique pair.

\subsection{Away from the diameter}
For $0<K\le R$ the midpoint annulus has radius comparable to $R$
and bounded radial thickness. Its intersection with the central
strip has
\begin{equation}\label{eq:shortMk}
 M_k\ll 1+W/K
\end{equation}
points. Indeed, unless the strip width is comparable to $R$ or
larger, its intersection is covered by two arcs of bounded
thickness and length $O(1+W/K)$: over the coordinate parallel to
$k$ the circle has bounded slope there. In the other case pack the
whole annulus. For $W<K\le R$, \eqref{eq:shortMk} gives
$M_k^2\ll M_k$ and this costs $O(P)$.
\input{sections/shortcaps}

\subsection{Bands near the diameter}
For $K>R$, nonemptiness forces $K\le2R+O(h)$. Use one band
$|2R-K|\le C_1h$, given the scale $j=h$, and interior dyadic
bands $j\le2R-K\le2j$, starting at $j=C_1h$; endpoints may be
assigned to either band. Here $C_1$ is a sufficiently large fixed
constant. The number of integral $k$ per band is $O(R(1+j))$ by
packing. Put
\[
 T_j=H/(H+Rj)^{1/2}.
\]
For each $k$ in the band, the admitted midpoints lie in at most
two rectangles of width $O(W/R)$ parallel to $k$ and length
$O(T_j)$ perpendicular to $k$. The parallel bound is the strip in
\eqref{eq:midpoint}. Its squared coordinate is $O(1)$, hence
absorbed by $O(H)$. On the first band the perpendicular coordinate
is $O(\sqrt H)$. On each interior band its absolute value is
comparable to $\sqrt{Rj}$, and rationalizing the difference of the
square roots of the bounding squared radii gives length
$O(H/\sqrt{Rj})$ on each half-line.

Assign each admitted point to just one rectangle. The sum of the
squares of the two counts controls $M_k^2$ up to a factor two.
If $T_j<1$, each bounded rectangle contributes only a constant
times its actual population. Hence those bands cost $O(P)$. The
remaining bands have $j\ll H^2/R$ and there are $O(\log(2H))$
of them. If $L$ admitted points in a rectangle are not collinear,
their convex hull has area at least $(L-2)/2$: triangulate using
all the points as vertices, with at least $L-2$ nondegenerate
triangles, whose doubled areas are positive integers. Thus
$L^2\ll L+(WT_j/R)^2$. The same bound holds for bounded $L$
without a noncollinearity hypothesis. All the linear terms cost
$O(P)$. The total area-square cost over the remaining bands is
\begin{align*}
 \ll (W^2/R)\sum_j(1+j)T_j^2
 \ll W^2H/R+(WH/R)^2\log(2H),
\end{align*}
since $\sum_j T_j^2\ll H$ and $jT_j^2\le H^2/R$.

\subsection{Collinear populations}
It remains to count collinear rectangles with large population.
Let $L\le\#\text{points}<2L$ for a dyadic $L$ above a sufficiently
large constant $L_0$. Packing gives $L\ll T_j$. The line direction
is a primitive $r\in\Z^2$, unique up to sign. Its two extreme
points are separated by at least $L-1$ primitive steps. The length
and strip bounds give
\[
 1\le |r|\ll T_j/L,\qquad |k\cdot r|\ll W/L.
\]
For a fixed $r$, the integer $m=k\cdot r$ has $O(1+W/L)$ choices.
For each $m$ the possible $k$ lie on a line at distance
$|m|/|r|\le R/2$ from the origin (increase $L_0$). Its integral
points have spacing $|r|$ by primitivity. On either half of the
line the radial coordinate, where $K>R$, has derivative in absolute
value at least $\sqrt3/2$ with respect to arclength. Therefore the
radial band, of width $O(j)$, contributes at most $O(1+j/|r|)$
points. This includes $m=0$ and bands narrower than the lattice
spacing. Each $k$ has at most two rectangles. Using
$\#\{0<|r|\le X\}\ll X^2$ and $\sum_{0<|r|\le X}1/|r|\ll X$
for $X\ge1$ (an empty range contributes nothing), the cost at this
level and band is
\[
 \ll L^2(1+W/L)
 \sum_{0<|r|\ll T_j/L}(1+j/|r|)
 \ll(1+W/L)(T_j^2+jT_jL).
\]
Summing over dyadic $L_0\le L\ll T_j$ gives
\[
 \ll T_j^2(\log(2T_j)+W)+jT_j^2+jWT_j\log(2T_j).
\]
Summing all but the last term costs
$O(H\log(2H)+HW)$ since $H\le R$. For the last term, partition
$h\le j\le H^2/R$ into dyadic intervals measured down from
$H^2/R$: each contains only boundedly many of our scales.
If $j\asymp (H^2/R)2^{-m}$, then $T_j\asymp 2^{m/2}$ and
$jT_j\log(2T_j)\ll(H^2/R)2^{-m/2}(1+m)$; the sum is $O(H^2/R)$.
This argument requires no occupied band near its upper endpoint;
for bounded $H$ it is just a sum of boundedly many terms. Since $H\le R$, the collinear cost is $O(H\log(2H)+HW)$.

Finally $W^2H/R\le HW$ and $(WH/R)^2\log(2H)\le W^2\log(2H)$.
If $W\le H/\log(2H)$ the logarithmic term is at most $HW$; otherwise
$\log(2W)\asymp\log(2H)$. Combining the ranges gives
\eqref{eq:maincount}. Bounded rectangles were charged to their
admitted points, not to a larger unrestricted population: this
justifies the use of the actual restricted $P$.

\subsection{Four-site identities for the signed lower bound}
For two pairs $(n,n-k)$ and $(n',n'-k)$ of the same displacement put
\begin{equation}\label{eq:pv}
 p=n+n'-k-2z,\qquad v=n-n'.
\end{equation}
The four doubled centered sites are $p\pm v\pm k$, with independent
signs. Adding and subtracting their squared lengths gives
\begin{align}
 |p|^2+|v|^2+|k|^2&=4R^2+O_C(H),\label{eq:sumthree}\\
 |p\cdot v|&\ll_C H,\label{eq:pvprod}\\
 |p\cdot k|+|v\cdot k|&\ll_\tau W.\label{eq:projections}
\end{align}
In the last line the individual squared-radius differences equal
$(p+v)\cdot k$ and $(p-v)\cdot k$.

%% file: sections/shortcaps.tex
\subsection{Resolving short displacements by direction}
Consider the remaining displacements $K\le|k|<2K$, $|k|\le W$,
where henceforth $K$ is dyadic. Write $L=W/K\ge1$. The admissible
midpoints lie within $O(H/R)$ of the circle of radius
$(R^2-|k|^2/4)^{1/2}\asymp R$. Their directions lie in at most two
arcs of total angular length $O(\min(1,L/R))$, by
\eqref{eq:midpoint}. Assign points on shared boundaries only once.
We shall use two elementary observations. If a rectangle of area $A$
contains $N$ admissible lattice points not on one line, then
$N\le2+2A$: a triangulation through all the points has at least
$N-2$ triangles of area at least $1/2$. If instead $N\ge3$ points
are collinear, their extremes differ by at least $N-1$ steps in a
primitive integral direction. Both observations apply in a translated
lattice and to subsets of its sites.

First let $L\le\sqrt H$. The two arcs lie in rectangles of length
$O(L)$ parallel to $k$ and width $O(H/R)$ perpendicular to $k$,
since the sagitta costs $O(L^2/R)$. A noncollinear or bounded
population costs $N^2\ll N+(LH/R)^2$. Summed over $O(K^2)$
displacements per scale, these contributions are
$O(P+(HW/R)^2\log(2W))$. For a remaining rectangle of population
$T\le N<2T$, let $r$ be its primitive direction and $d=|r|$.
Then $d\ll L/T$ and $|\det(k,r)|\ll KH/(RT)$.
For determinant zero, each $k$ is a multiple of $r$ and $N\ll L/d$.
Without a split in $T$, the total for these rectangles at scale $K$ is
\[
 \ll KL^2\sum_{0<|r|\le 2K}|r|^{-3}\ll W^2/K.
\]
Indeed the number of multiples is $O(K/d)$, including both signs.
The powers-of-two sum is $O(W^2)$. For a nonzero determinant there
are $O(KH/(RT))$ possible integers. For each and for fixed $r$,
the $k$ lie on a line with spacing $d$, hence there are
$O(1+K/d)$ choices in the radius-$2K$ disk. With $T$ now dyadic,
the square cost at this level is
\[
 \ll T^2\frac{KH}{RT}\big((L/T)^2+K L/T\big)
 =\frac{KH}{R}\big(L^2/T+K L\big).
\]
Here we used $\sum_{0<|r|\le D}1\ll D^2$ and
$\sum_{0<|r|\le D}|r|^{-1}\ll D$; an empty direction range
has zero cost. Summing first $T\ll L$ then $K\le W$ gives
$O(HW^2/R)$, since $\sum_K K^{-1}\ll1$ and
$\sum_K K\log(2+W/K)\ll W$. This is $O(HW)$.

Next suppose $L>\sqrt H$. Use equiangular caps with width comparable
to $\sqrt H/R$. At most $N_0\ll L/\sqrt H$ meet the allowed arcs.
Each cap fits in a rectangle of tangential length $O(\sqrt H)$ and
normal width $O(H/R)$. Bounded or noncollinear populations are at
most $O(1+H^{3/2}/R)$, so their combined square cost at this
scale is
\[
 \ll K^2 N_0^2(1+H^{3/2}/R)^2
 \ll W^2/H+(HW/R)^2 .
\]
After summing the scales, the first term is $O(HW)$. For the other
caps use Cauchy's inequality to bound the square of their total
population by $N_0$ times the sum of their squared populations.
Write $u$ for a cap normal. At dyadic occupancy $T$ the extreme-point
bound now gives
\[
 d=|r|\ll D:=\sqrt H/T,\qquad |r\cdot u|\ll H/(RT).
\]
At an actual midpoint, the strip in \eqref{eq:midpoint} bounds the
normal component of $k$ by $O(W/R)$; rotating to $u$ costs
$O(K\sqrt H/R)=O(W/R)$. Consequently
$|\det(k,r)|\ll WD/R$. The cap-normal condition for fixed $r$
restricts $u$ to at most $O(1+D/d)$ of the equally spaced normals:
the admissible angular length is $O(\min(1,H/(RTd)))$.
Thus before the factor $N_0$ the square cost at occupancy $T$ is
\begin{align*}
 &\ll T^2(1+WD/R)\sum_{0<|r|\ll D}
           (1+K/|r|)(1+D/|r|)\\
 &\ll (1+WD/R)\big[H+K\sqrt H\,T\log(2+D)\big].
\end{align*}
The logarithm uses $\sum_{0<|r|\ll D}|r|^{-2}\ll\log(2+D)$.
The first line counts determinants including zero, then possible
$k$ for that determinant, then caps for that direction; each fixed
$k$ and cap has just one population. Summing dyadic $T\ll\sqrt H$
gives
\[
 \ll H\log(2H)+KH+WH^{3/2}/R+(KWH/R)\log^2(2H).
\]
In particular $\sum_T T\log(2+\sqrt H/T)\ll\sqrt H$.
Multiply by $N_0\ll W/(K\sqrt H)$ and sum the dyadic $K\le W/\sqrt H$.
The four resulting terms are at most constant multiples of
\[
 W\sqrt H\log(2H),\quad W\sqrt H\log(2W),\quad
 W^2H/R,\quad (W^2\sqrt H/R)\log^3(2H).
\]
Each is $O(HW)$ since $W\le R$ and $\log^3(2H)\ll\sqrt H$.
Adding the two types of caps costs at most a factor two after squaring.
Altogether $0<|k|\le R$ contributes
$O(P+HW+(HW/R)^2\log(2W))$.

%% file: sections/binenergy.tex
\subsection{A matching order for full shells}\label{sec:binenergy}
The logarithm in the preceding upper bound is sometimes necessary.
The following lower estimate uses one common set of sites, not two
independent lists. Partition the squared labels in the shell into
$O_{C,\tau}(H/W)$ half-open bins of diameter at most $\tau W$,
assigning the last endpoint to its bin. For one subset let $b_j$
be the bin sizes, $B=\sum b_j>0$, $E=\sum b_j^2$ and $D=E/B$.

\begin{proposition}\label{prop:binenergy}
In addition to $\sum_{k\ne0}M_k^2\ge P\ge E-B$, if
$D$ exceeds a sufficiently large constant depending on $C$, then
\[
 \sum_{k\ne0}M_k^2\gg_C (E/R)^2\log(2+D).
\]
Consequently for the full shell, uniformly in $z$, provided that
$R^{2/3}\le W\le H\le R$ and $H\ge A_C R^{2/3}$ with $A_C$
sufficiently large, as $R\to\infty$,
\[
 \sum_{k\ne0}M_k^2\asymp_{C,\tau} HW+(HW/R)^2\log(2W).
\]
\end{proposition}

\begin{proof}
Put $F_j(x)=\sum_{n\text{ in bin }j} e(n\cdot x)$ and
$G(x)=\sum_j|F_j(x)|^2$. The constant coefficient of $G$ is $B$,
and every other coefficient is nonnegative and at most $M_k$.
Hence the sum of squares dominates $\int_{\T^2}|G-B|^2$.
It also dominates $P$, which counts every distinct same-bin pair.

In a disk inside the fundamental square write $x=\rho u_\theta$.
The angular mean of $e(-z\cdot x)F_j(x)$ is
$\sum_{n\text{ in bin }j}J_0(2\pi\rho|n-z|)$ by
\cite[(10.9.1)]{DLMF}. We have $\big||n-z|-R\big|\ll_C1$.
For all sufficiently large integers $m$ and
$|R\rho-m-1/8|\le1/24$, $0<\rho<c_C$, the leading cosine in
the fixed-order expansion \cite[(10.17.3)]{DLMF} is bounded below
by a positive constant at every such site. Indeed its phase is
$2\pi\rho|n-z|-\pi/4$, and replacing $|n-z|$ by $R$ changes
it by $O_C(\rho)$. The remainder is $O((R\rho)^{-3/2})$.
Thus each Bessel value is at least $c(R\rho)^{-1/2}$.
Cauchy's inequality on the angular means now gives
$\operatorname{mean}_\theta G\ge c^2E/(R\rho)$.
For $m\le c' D$, decreasing $c'$ if necessary, this is at least
$2B$; in particular the mean of $G-B$ still dominates
$E/(R\rho)$ up to a positive constant. Packing in an annulus of
bounded radial width gives $D\le B\ll_C R$, so $c'$ can also ensure
$\rho<c_C$ throughout. A second application of Cauchy's inequality
and integration with measure $\rho\dd\rho$ gives a lower bound of
order $(E/R)^2\sum_{m_0\le m\le c'D}1/m$. This proves the first
assertion for large $D$; subtracting the constant before this
integration is essential.

For the full shell a translated smooth minorant from
Lemma~\ref{lem:poisson} gives $B\gg_C H$ when $A_C$ is large
(the error is $O_C(R/\sqrt H)$). By Cauchy's inequality on the
bins, $E\gg_{C,\tau} HW$ and $D\gg_{C,\tau} W$.
For large $R$ this proves the two terms of the lower estimate;
the stated comparison is asymptotic as $R\to\infty$.
For the upper estimate use Theorem~\ref{thm:count} and the
first-moment bound $P\ll_{C,\tau}HW$ from the introduction.
\end{proof}

For example, when $H=R$ and $W=R/(\log R)^{2/3}$ the second
term exceeds $HW$ by an unbounded factor although $W/H\to0$.
This example concerns the unsigned count, not the signed
observation below.

\subsection{A narrow-gap example with few pairs}
The other logarithm in Theorem~\ref{thm:count} has a different
source: reflection across a coordinate axis makes many chords on
each of a sequence of near-diameter rows exactly parallel and equal.

\begin{proposition}\label{prop:reflection}
Fix $0<\kappa\le1$. For every sufficiently large real $R$, take
$z=0$ and $\kappa R\le H\le R$.
There is one common restricted set of $O_C(R^{3/4})$ sites such that,
simultaneously for $1\le W\le H$,
\[
   P\ll_{C,\tau,\epsilon} W R^{3/4+\epsilon},
   \qquad \sum_{k\ne0}M_k^2\gg_{C,\kappa} R\log R.
\]
In particular at $W=1$ the restricted first moment is $o(R)$
and the second moment has order $R\log R$.
\end{proposition}

\begin{proof}
Fix $0<c<\min(C\kappa,1)$. For $1\le j\le\lfloor\sqrt R\rfloor$ put
$y_j=\lfloor R\rfloor-j$ and take the sites $(m,\pm y_j)$ with $m$ a positive
integer and
\[
             R^2-y_j^2\le m^2\le R^2-y_j^2+cR.
\]
Since $R-y_j\in[j,j+1)$ and $R+y_j\asymp R$, we have
$R^2-y_j^2\asymp Rj$; the interval for $m$
has length $cR/(\sqrt{R^2-y_j^2+cR}+\sqrt{R^2-y_j^2})
\asymp_c\sqrt{R/j}$. Even its shortest length tends to infinity.
Thus the row has order $\sqrt{R/j}$ choices; summing their counts
bounds the total size by $O_C(R^{3/4})$. Every reflected pair
has equal labels and difference $k_j=(0,2y_j)$. These displacements
are distinct, so their squared multiplicities contribute at least
a constant times $R\sum_{j\le\sqrt R} j^{-1}$. For each first site
there are only $O_\tau(W)$ possible integral second labels, and each
has $O_\epsilon(R^\epsilon)$ representations by the two-squares
divisor bound. This proves the upper estimate for $P$.
At $W=1$ Theorem~\ref{thm:count} supplies the matching upper bound.
\end{proof}

\subsection{Full shells at a rational center}
At the origin the first moment can be bounded by a short-interval
correlation estimate at polynomial thickness.

\begin{proposition}\label{prop:origin-sharp}
For a fixed rational center $z$, $0<\eta\le1$, and
$R^\eta\le H\le R$, arbitrary independent restrictions satisfy
\[
        P\ll_{z,C,\tau,\eta} H(W+\log R),\qquad
        \sum_{k\ne0}M_k^2\ll_{z,C,\tau,\eta}\mathcal B_R(H,W).
\]
For the full shell at the origin, fixed $0<\kappa\le1$, and
$\kappa R\le H\le R$, the order for \emph{every} $1\le W\le H$ is
\[
       \sum_{k\ne0}M_k^2
       \asymp_{C,\tau,\kappa} RW+R\log R+W^2\log(2W)
       \qquad (R\longrightarrow\infty).
\]
\end{proposition}

\begin{proof}
Write $z=b/q$ with fixed integral $b,q$ and $q\ge1$. The
integral label $|qn-b|^2$ has at most $r_2(l)$ preimages at value
$l$. In a containing interval $(x,x+Y]$ with
$x\asymp_q R^2$, $Y\asymp_{q,C}H$, the first moment is bounded by
summing the correlations of $r_2(l),r_2(l+h)$ for
$|h|\le \tau q^2 W$. By symmetry we may use the smaller label first.
Write $g(l)=r_2(l)/4$. It is nonnegative and multiplicative with
$g(p^a)\le a+1$; at odd primes $g(p)=1+\chi_4(p)$.

For $1\le h\le \tau q^2 W$, apply Henriot's discriminant-uniform
upper bound \cite[Corollary~1 and its following remark]{Henriot}
to $T,T+h$ and $F(a,b)=g(a)g(b)$, with the correction
in \cite[pp.~375--377]{HenriotErr}. The polynomials are primitive
and monic, so the corrected discriminant parameter is $h^2$;
the product over ordinary sieve primes starts at $p>2$, including
when $h$ is odd. Here $Y>x^{\eta/3}$ for large $R$, and
$x$ exceeds any fixed multiple of $(1+h)^{1/2}$.
The hypotheses on $F$ follow from multiplicativity on coprime
products and the divisor bound at every fixed positive exponent.
Each linear factor has one root at every prime power. Away from
$2h$ the local upper factors, on enlarging the nonnegative series
to its Euler product, are bounded by
\[
 (1-2/p)\big(1+2g(p)/p+O(p^{-2})\big)
       =1+2\chi_4(p)/p+O(p^{-2}).
\]
The primes dividing $2h$ cost at most
$\prod_{p\mid 2h}(1+C_1/p)$ for an absolute $C_1$ after enlargement:
use the remark following Henriot's corollary for its discriminant
factor. Mertens' bounds in the two classes modulo four show that
the product of ordinary factors is bounded with all odd primes
included; deleting those dividing $h$ costs at most another such
factor. Consequently
\[
 \sum_{x<l\le x+Y}g(l)g(l+h)
 \ll_{q,C,\tau,\eta}Y\prod_{p\mid h}(1+C_2/p)
\]
for an absolute $C_2$. The mean of this last product over positive
$h\le T_0$ is bounded: expand over squarefree divisors and use
$\prod_p(1+C_2/p^2)<\infty$.
At $h=0$ apply the same single-polynomial upper bound with
$g^2$ and $T$; its odd local factors are
$1+(1+2\chi_4(p))/p+O(p^{-2})$, giving $O_\eta(Y\log x)$.
This treats the diagonal of the label sum, not just identical
sites. Summation gives the claimed bound for $P$. Since
$\log R\le\eta^{-1}\log H$, Theorem~\ref{thm:count} gives the first
second-moment assertion.

For the last assertion, Proposition~\ref{prop:reflection} gives
the middle term by monotonicity of the unrestricted multiplicities.
The translated minorant from the proof of
Proposition~\ref{prop:binenergy} gives $B\gg_{C,\kappa} R$.
Hence $E\gg_{C,\tau,\kappa} RW$ and $D\gg_{C,\tau,\kappa}W$.
Once $W$ exceeds a sufficiently large fixed constant, $E-B$
and the angular-mean bound supply respectively $RW$ and
$W^2\log(2W)$. For bounded $W$ the reflected lower bound suffices.
The upper bound follows from the first assertion, say with
$\eta=1/2$ for all sufficiently large $R$.
\end{proof}

%% file: sections/weighted.tex
\section{A sharp weighted bound and its antecedent}\label{sec:weighted}

For arbitrary complex coefficients supported on $\A$, define
\[
 D=\sum_{n\in\A}|a_n|^2,\qquad
 B_k=\sum_{\substack{n,m\in\A\\n-m=k\\
                         |q_z(n)-q_z(m)|\le W}}|a_na_m|.
\]
The term $k=0$ is included in the following estimate.

\begin{proposition}\label{prop:weighted}
For $1\le W\le H\le R$ and every real $z$,
\begin{equation}\label{eq:weighted}
 \sum_k B_k^2\ll_C \sqrt W\,D^2.
\end{equation}
The exponent $1/2$ of $W$ cannot be decreased uniformly. A fixed
multiple of $W$ in the restriction changes only the constant.
\end{proposition}

\begin{proof}
We first record a local packing fact. A disk of radius $L$, with
$1\le L\le C_2\sqrt R$ for a fixed $C_2$, contains $O_{C,C_2}(L)$
points of $\A$. The shell has bounded radial thickness. Its central
circle inside the enlarged disk has arc length $O(L)$ for large
$R$; a bounded-disk covering and disjoint lattice disks prove the
claim. Bounded $R$ is again harmless.

Fix a sufficiently large constant $C_1$. When
$|k|\le C_1\sqrt W$, Cauchy--Schwarz gives $B_k\le D$, so
\[
 \sum_{|k|\le C_1\sqrt W}B_k^2
 \le D\sum_{\substack{n,m\in\A\\|n-m|\le C_1\sqrt W}}|a_na_m|
 \ll_C \sqrt W\,D^2.
\]
The last step uses the local packing fact for each site and
$2|a_na_m|\le |a_n|^2+|a_m|^2$. This argument remains valid when the
squared-radius restriction is omitted in this short-displacement range.

For $C_1\sqrt W<|k|\le R$, the midpoint proof of
\eqref{eq:shortMk} still applies, since its central radius is
comparable to $R$. It gives $M_k\ll 1+W/|k|\ll\sqrt W$.
Cauchy--Schwarz on those terms, followed by summation over $k$,
bounds this part by
\[
 O(\sqrt W)\sum_{n,m}|a_n|^2|a_m|^2=O(\sqrt W D^2).
\]

It remains to consider $|k|>R$. Expand $B_k^2$ with
$m=n-k$, $m'=n'-k$, and put $v=n-n'=m-m'$. When
$|v|\le C_1\sqrt W$, drop the restrictions on $k$ and on squared
radii, and sum first over $v$. The resulting expression is
\[
 \sum_{|v|\le C_1\sqrt W}
       \left(\sum_{n,n-v\in\A}|a_na_{n-v}|\right)^2,
\]
which is bounded by the short-displacement argument.

Otherwise fix $n,n'$ and write $u=n-z$. Subtracting the two
admissible squared-radius differences gives
\[
 |k\cdot v|\le W,\qquad
 \bigl||k|^2-2u\cdot k\bigr|\le W.
\]
In orthonormal coordinates parallel and perpendicular to $v$, write
$k=(s,t)$ and $u=(a,b)$. Then
\[
 |s|\le\frac W{|v|}\le\frac{\sqrt W}{C_1},\qquad |t|\ge R/2
\]
for large $R$, and the second inequality above gives
\[
 |t-2b|\le\frac{W+s^2+2|as|}{|t|}\ll_C 1+\sqrt W.
\]
Thus $k$ lies in a disk of radius $O_C(\sqrt W)$. It also lies
in an annulus of bounded radial width centered at $u$, since
$|k-u|^2=|u|^2+O(W)$ and $|u|\asymp R$. The local packing
argument gives $O_C(\sqrt W)$ choices of $k$. Applying
\[
 2|a_na_{n'}a_ma_{m'}|
       \le |a_na_{n'}|^2+|a_ma_{m'}|^2
\]
and using the same count with the two pairs interchanged completes
the proof of \eqref{eq:weighted}.

For sharpness take integral $R$, $z=0$, and coefficients one at
$(R,j)$ for $0\le j\le c\sqrt W$, and zero elsewhere, with a fixed
small $c>0$ depending on $C$. These sites belong to $\A$ and every
pair passes the difference restriction. If their number is $L$,
then $L\asymp_C\sqrt W$ and their additive energy is
\[
 \sum_{|h|<L}(L-|h|)^2\asymp L^3.
\]
This is the order of $\sqrt W D^2$; in particular no smaller power
works as $W$ grows.
\end{proof}

\subsection{Deduction from the earlier annular estimate}
We explain why Proposition~\ref{prop:weighted} has an immediate
antecedent. Use the \emph{journal version} of
\cite[Proposition~2.4, (2.13)]{BBZ}: its
$(1+\kappa)^{1/4}(1+\kappa^2 h)^{1/4}$ factor is sharper than the
displayed statement in the preprint. Take
$h=1/R$ and $\kappa^2$ comparable to a squared-window width $W$.
Since $1\le W\le R$, the resulting $L^2\to L^4$ norm is
$O(W^{1/8})$. For the relation to later spectral-projector bounds,
see \cite[\S1.2.5]{GRM}.

The same proof works for a translated window. Divide the circle
into quadrants about its center, as in \cite[p.~1603]{BBZ}, before
applying the cap argument. This avoids opposite caps. Translating
every cap by $z$ translates each two-cap sumset by $2z$, so the
bounded-overlap assertion of their Lemma~2.5 is unchanged. The
frequency points are still integral, hence the same torus
orthogonality applies. Each cap is contained in a rectangle of
length $O(\sqrt W)$ and bounded width, whose lattice count is
$O(\sqrt W)$ uniformly in its location. Equations (2.15)--(2.17)
of \cite{BBZ} therefore give, on each translated window,
\begin{equation}\label{eq:priorwindow}
 \left\|\sum a_n e(n\cdot\alpha)\right\|_4
      \ll W^{1/8}\left(\sum|a_n|^2\right)^{1/2}.
\end{equation}
This is a deduction from that proof; translation is not being
attributed to its theorem statement.

Partition the squared-radius axis into half-open bins of length
$W$. Every admitted pair lies in the same bin or two neighboring
bins. Let $F_B$ have coefficients $|a_n|$ on bin $B$. Positivity,
the triangle inequality in $\ell^2(k)$, Parseval and H\"older give
\begin{align*}
 \left(\sum_k B_k^2\right)^{1/2}
 &\le\sum_{B\sim B'}\|F_B\overline{F_{B'}}\|_2\\
 &\le\sum_{B\sim B'}\|F_B\|_4\|F_{B'}\|_4\\
 &\ll W^{1/4}\sum_{B\sim B'}\|a_B\|_2\|a_{B'}\|_2
 \ll W^{1/4}D.
\end{align*}
A fixed bounded number of neighboring bins is used at an endpoint;
each bin is charged only boundedly often. For fixed-width multiples
at $W=1$ enlarge the window; for $W\asymp R$ subdivide into
boundedly many windows if necessary. Squaring proves
\eqref{eq:weighted} directly from the earlier estimate.

\subsection{The thinner unrestricted shell}
There is also prior overlap with \eqref{eq:fullenergy}. If
$H\le cR^{2/3}$ for fixed $c$, the usual caps have length
$O(\sqrt H)$, width $O(H/R)$, and bounded area. The argument in
\cite[Lemma~2.1]{DG} bounds the number of caps with occupancy
comparable to $L$, above a fixed constant, by $O(H/L^2)$.
This count is unchanged under translation. To see the relevant
point, a highly occupied cap is collinear, and its primitive
integral difference direction has length
$d\ll\sqrt H/L$. A fixed direction can occur in at most
$O(1+\sqrt H/(Ld))$ caps, by their angular spacing. Summing over
those directions gives $O(H/L^2)$.

For unit coefficients, \cite[(2.16)--(2.17)]{BBZ} bounds the fourth
power norm by a constant times the square of the sum of cap
occupancies to power $3/2$. Low occupancies contribute $O(|\A|)$,
while the dyadic high occupancies contribute
\[
 \sum_{L\text{ dyadic}} O(HL^{-1/2})=O(H).
\]
Thus these earlier arguments give $E(\A)\ll |\A|^2+H^2$ in that
thin range, including translated centers. If $W\ge c_0H$ for a
fixed $c_0>0$, they even give the off-zero inequality
$\sum_{k\ne0}M_k^2\ll_{C,\tau,c_0}P+HW$ in this range. Indeed
partition the squared labels into $J_0=O_{C,\tau,c_0}(1)$ bins of
diameter at most $\tau W$. Their occupancies $A_j$ satisfy
$\sum_j A_j^2\le P+|\A|$, since all distinct same-bin pairs qualify.
Thus $|\A|^2\le J_0(P+|\A|)\le J_0P+
\tfrac12|\A|^2+\tfrac12J_0^2$, while $H^2\ll_{c_0}HW$.
This direct overlap is stronger than a matching power of $R$.
It does not apply with a fixed constant when $W/H\to0$. The present proof of
\eqref{eq:maincount} treats the separate difference restriction
and the whole range $H\le R$ in one four-site count. At the origin,
the kernel estimate in \cite[Theorem~1.4]{DG} actually implies the
$H^2R^\epsilon$ full-energy scale for every $1\le H\le R$, with
an elementary supplement outside its power window. Indeed fix
$0<\epsilon<1$ and take $\kappa=\epsilon/4$. If $H>R^\kappa$,
enclose the squared-radius shell in an origin-centered round
annulus of radial width $O_C(H/R)$; the power-window hypothesis
holds for a slightly smaller positive exponent. At $H\asymp_C R$
one may use boundedly many overlapping annuli of radial width
less than one, with a bounded enlargement of the constant.
The $p=4$ kernel bound there, taken with loss $R^{\epsilon/4}$
before taking fourth powers, gives $O_{C,\epsilon}(H^2R^\epsilon)$
for the exact full energy, by positivity of the quadruple count
(or the triangle inequality for a cover by boundedly many windows).
If instead $H\le R^\kappa$, the divisor bound gives
$|\A|\ll_{C,\epsilon} HR^{\epsilon/8}$ and the trivial
$E(\A)\le|\A|^3$ is already $O_{C,\epsilon}(H^2R^\epsilon)$.
This does not prove the two-width, off-zero result when $W\ll H$,
and neither origin-only argument replaces
$P$ by a divisor estimate uniformly at every real center.

In the thicker unrestricted range $H\gtrsim R^{2/3}$ there is
a further comparison up to $R^\epsilon$ loss:
\cite[Corollary~4.5 and Remark~4.7]{DG} give the kernel estimate in
radial widths $\delta\ge\lambda^{-1/3}$ by an argument which also
works for translated circles. The small-cap estimates are invariant
under a common translation of frequencies: the resulting Fourier
modulation has modulus one, and differences of lattice points used
in counting directions remain integral. The needed wide-window
occupancy bound is uniform in the center by the preceding smooth
majorant. Thus, with comparable fixed window factors absorbed by
enlargement or a bounded cover, their argument gives $H^2R^\epsilon$
for the unrestricted translated energy in this thicker range.
This is an implication of their method, not a statement that their
Theorem~1.4 directly treats arbitrary shifts. Here the bound
$|\A|^2+H^2\log(2H)$ gives a logarithmic rather than power loss
using the same wide-window occupancy estimate. Neither unrestricted
argument retains the independent width $W$.
For example, at the origin with $W=1$, the nonzero-displacement
bound in \eqref{eq:origin} is $O_\epsilon(HR^\epsilon)$,
whereas \eqref{eq:weighted} with unit coefficients has
$|\A|^2$ in the zero-displacement term alone. Merely applying the
latter estimate does not recover the former.

%% file: sections/shear.tex
\section{The signed sine observation}\label{sec:shear}

The shear is a way to distinguish a signed diagonal sum from its
off-diagonal error. Averaging in the vertical variable discards
frequency sums and restricts the remaining frequency differences;
averaging in the two-dimensional shear variable then groups pairs
by their integral displacement. Only the second average invokes
Theorem~\ref{thm:count}. We spell out the two operations separately,
since the diagonal itself can have either sign.

Choose once and for all a nonnegative even Schwartz function $w$ on
$\R$ such that
\[
 \int_\R w(u)\dd u=1,\qquad
 \supp\widehat w\subset(-1,1),\qquad
 \widehat w(\xi)=\int_\R w(u)e(-u\xi)\dd u.
\]
Such a choice is obtained by taking a nonzero real even smooth
function supported in $(-1/2,1/2)$, squaring the modulus of its
inverse Fourier transform, and normalizing its integral. Convolution
of the two compact supports gives the asserted Fourier support.
In particular $\widehat w$ is real and even,
$|\widehat w|\le1$, and $\widehat w(0)=1$.

Fix $C_0>C+1$. On the shell $\A$ define
\begin{equation}\label{eq:heights}
 t_n=\sqrt{R^2+C_0H-q_z(n)},\qquad
 U=4\sqrt{C_0+C}\,\frac{\sqrt H}{W}.
\end{equation}
Then
\begin{equation}\label{eq:heightband}
 \sqrt{C_0-C}\sqrt H\le t_n\le\sqrt{C_0+C}\sqrt H.
\end{equation}
For coefficient lists $|b_n|,|c_n|\le1$, a real interval $I$,
a vertical center $t_0\in\R$, and $\alpha\in\T^2$, put
\begin{align}
 \mathcal H_b(\alpha,u;I)
   &=\sum_{\substack{n\in\A\\q_z(n)\in I}}
      b_n e(n\cdot\alpha)\sin(2\pi(t_0+Uu)t_n),\label{eq:Hb}\\
 Z_{b,c}(\alpha;I,J)
   &=2\int_\R w(u)\mathcal H_b(\alpha,u;I)
                         \overline{\mathcal H_c(\alpha,u;J)}\dd u,\label{eq:Zbc}\\
 D_{b,c}(I,J)
   &=\sum_{\substack{n\in\A\\q_z(n)\in I\cap J}}
                         b_n\overline{c_n},\label{eq:diagonal}\\
 E_{b,c}(\alpha;I,J)&=Z_{b,c}(\alpha;I,J)-D_{b,c}(I,J).
 \label{eq:error}
\end{align}
Either endpoint convention, including a singleton interval, is allowed.
All sums are finite, so the integral and expansions require no limiting
interchange.

\begin{theorem}\label{thm:shear}
Take $1\le W\le H\le R$, an arbitrary real $z$, and fixed bounded
lists as above. For each pair of intervals $I,J$, let $M_k,P$ use
tolerance $W$ and the respective restrictions $q_z(n)\in I$,
$q_z(m)\in J$. For every prescribed real $t_0$,
\begin{equation}\label{eq:shearl2}
 \|E_{b,c}(\cdot;I,J)\|_2^2
       \ll_{C,C_0,w}P+\mathcal B_R(H,W).
\end{equation}
The constant is independent of that prescribed $t_0$. At $z=0$,
\begin{equation}\label{eq:originshear}
 \|E_{b,c}(\cdot;I,J)\|_2
       \ll_{C,C_0,w,\epsilon}\sqrt{HW}\,R^\epsilon
 \qquad(\epsilon>0).
\end{equation}
The shear mean of $Z_{b,c}$ is exactly $D_{b,c}$.
\end{theorem}

\begin{proof}
The product identity $2\sin A\sin B=\cos(A-B)-\cos(A+B)$ and
evenness of $w$ give a difference multiplier
\begin{equation}\label{eq:multiplier}
 m_{t_0,U}(n,m)=
 \cos(2\pi t_0(t_n-t_m))\widehat w(U(t_n-t_m)).
\end{equation}
The sum-frequency term is zero, since
\[
 U(t_n+t_m)\ge
 8\sqrt{(C_0+C)(C_0-C)}\,\frac HW>1.
\]
This includes $W=H$. The difference multiplier is exactly one when
$n=m$. If $d=q_z(n)-q_z(m)$, then
\begin{equation}\label{eq:gapnormalization}
 \frac{2|d|}{W}\le |U(t_n-t_m)|
 \le 2\sqrt{\frac{C_0+C}{C_0-C}}\frac{|d|}{W},
\end{equation}
because $|t_n-t_m|=|d|/(t_n+t_m)$. Thus a nonzero multiplier
requires $|d|<W/2$ and its modulus is at most one.

After removing $n=m$, the coefficient of $e(k\cdot\alpha)$ is
\[
 A_k=\sum_{\substack{n,m\in\A\\n-m=k\\q_z(n)\in I, q_z(m)\in J}}
        b_n\overline{c_m}\,m_{t_0,U}(n,m),\qquad k\ne0.
\]
It has modulus at most $M_k$. Parseval and
Theorem~\ref{thm:count} prove \eqref{eq:shearl2}. The origin
estimate follows from Corollary~\ref{cor:energy}, with a smaller
internal exponent. There is no nonzero-frequency contribution to
the mean in $\alpha$, proving the final assertion.
\end{proof}

The word shear refers here to its literal linear dependence
$e(n\cdot\alpha)$. For example, a vertical interval of half-length
$v t_n$ has first translation harmonic proportional to
$\sin(2\pi v t_n)$; a linear shear of its center supplies precisely
that phase. Negative $v$ is interpreted by odd continuation of the
sine. No independent random phases on individual sites are introduced
by the observation.

For each fixed observation, Chebyshev's inequality gives a set of
shears of measure at least $3/4$ on which the error is bounded by
an adjusted constant times its displayed $L^2$ bound. The theorem
makes the constant in that bound uniform at each prescribed
vertical center. A simultaneous choice of shears over centers is
a separate maximal assertion, to which we now turn.

%% file: sections/maximal.tex
\section{Sharp cuts and simultaneous bounded vertical centers}\label{sec:maximal}

The maximal step is an application of the multiparameter
Rademacher--Menshov inequality rather than a new maximal theorem.
In M\'oricz's formulation, use the rectangle budget
$f(Q)=\sum_k M_k(Q)^2$, which is superadditive under a split in
any coordinate; Parseval gives the rectangle second-moment hypothesis
\cite[Theorem~8]{Moricz}. Real and imaginary parts can be handled
separately, and an interval rectangle is an alternating sum of at most
$2^d$ initial rectangles. We give the elementary dyadic argument
explicitly to make the fixed-coefficient condition clear.

\begin{lemma}\label{lem:dyadic}
Let $\mathcal P$ be a finite set of ordered pairs $(n,m)$ with
$n-m\ne0$, equipped with $d$ real coordinates and a fixed ordering
to break ties in each coordinate. Let $|a_{n,m}|\le1$, and let
$M_k$ be the number of pairs of displacement $k$. If
\[
 \sum_{k\ne0}M_k^2\le B,
\]
then the trigonometric sums over all rectangular interval cuts in
the $d$ coordinates satisfy
\begin{equation}\label{eq:dyadicmax}
 \left\|\sup_{\text{interval cuts}}
       \left|\sum_{(n,m)\text{ in the cuts}}
                   a_{n,m}e((n-m)\cdot\alpha)\right|\right\|_2
 \ll_d (1+\log(2+|\mathcal P|))^d\sqrt B.
\end{equation}
The same bound, multiplied by the product of the supremum-plus-
variation bounds, permits a bounded-variation multiplier in each
coordinate.
\end{lemma}

\begin{proof}
Pad each rank order to a power of two. An interval in one order is
a disjoint union of at most two dyadic blocks at each level; hence
a rectangle is a disjoint union of $O_d(L^d)$ product blocks,
where $L=1+\log(2+|\mathcal P|)$. Empty intersections are ignored.
At fixed levels in all $d$ orders, these product blocks partition
$\mathcal P$. For one such block $Q$, the Fourier coefficient at
$k$ has modulus at most its pair count $M_k(Q)$. Therefore
\[
 \sum_Q\left\|\sum_{(n,m)\in Q}
               a_{n,m}e((n-m)\cdot\alpha)\right\|_2^2
 \le\sum_k\sum_Q M_k(Q)^2
 \le\sum_k M_k^2\le B.
\]
The second inequality uses the actual disjoint pair partition at
these fixed levels.

For any cut, Cauchy--Schwarz bounds its squared sum by
$O_d(L^d)$ times the sum of squared block sums. Enlarge that last
sum to every block at every level tuple. There are $O_d(L^d)$
tuples, each paid by the previous display. This gives the squared
bound $O_d(L^{2d}B)$, uniformly over cuts, and proves
\eqref{eq:dyadicmax}. Ties cause no difficulty: every interval with
either endpoint convention selects a consecutive group in the
fixed rank order. Finally, discrete partial summation expresses a
bounded-variation factor as an integral of interval indicators with
total absolute mass bounded by its supremum plus variation. Apply
this in each coordinate and use the pointwise maximal bound.
\end{proof}

\begin{theorem}\label{thm:maximal}
Fix the shell, heights, coefficient lists and $U$ in
\eqref{eq:heights} before observing the shear. For any fixed $K>0$,
allow all sharp intervals $I,J$, all $|t_0|\le KU$, and replacement
of $U$ by any $U'\in[U,2U]$ in \eqref{eq:Hb}. With the same exact
diagonal subtraction,
\begin{equation}\label{eq:maximaltranslated}
 \left\|\sup_{I,J,\,|t_0|\le KU,\,U\le U'\le2U}
                    |E_{b,c}(\alpha;I,J)|\right\|_2
 \ll_{C,C_0,w,K,\epsilon}(P+HW)^{1/2}R^\epsilon.
\end{equation}
Here $P$ is the pair count at the working tolerance $W$. At $z=0$
the right side is $O_{C,C_0,w,K,\epsilon}(\sqrt{HW}R^\epsilon)$.
\end{theorem}

\begin{proof}
Take $\mathcal P$ to consist of all distinct-site pairs in the shell
with $|q_z(n)-q_z(m)|\le W$. Its three coordinates are
\[
 q_z(n),\qquad q_z(m),\qquad t_n-t_m.
\]
The coefficient before inserting the difference multiplier is
$b_n\overline{c_m}$, fixed in advance. Apply Lemma~\ref{lem:dyadic}
with the budget
$B\ll P+\mathcal B_R(H,W)$ from Theorem~\ref{thm:count}. The shell
has $O_C(R^2)$ sites uniformly in its location, so its pair count
has logarithm $O_C(\log(2R))$.

For the third coordinate $x$, the factor
\[
 \cos(2\pi t_0x)\widehat w(U'x)
\]
has uniformly bounded supremum and total variation when
$|t_0|\le KU$ and $U'\in[U,2U]$. Indeed it is supported in
$|x|<1/U'$, and after $y=U'x$ its derivative is bounded in
$L^1$ by a constant depending on $w,K$. Its support lies inside
the chosen pair restriction by \eqref{eq:gapnormalization}.
Partial summation in the third order now gives a bound
\[
 O_{C,C_0,w,K}\bigl(\log^3(2R)
                 \sqrt{P+\mathcal B_R(H,W)}\bigr),
\]
which implies \eqref{eq:maximaltranslated}. The sum-frequency
term remains zero for $U'\ge U$, and the diagonal multiplier
remains exactly one. The origin estimate follows as before. Only finitely many interval
cuts change the finite lists, and the remaining compact parameters
enter continuously. The supremum is therefore measurable.
\end{proof}

This proof also permits uniformly bounded-variation factors in the
first two coordinates. The resulting uniformity concerns a prescribed
family of such factors on the fixed lists. It does not permit all new
bounded lists to be chosen after the shear.

\begin{corollary}\label{cor:reference}
Fix a large reference $X_*=R^2$ at the origin and fixed smooth
compactly supported real tests. For all
\[
 \sqrt R\le H'\le R,\qquad |X'-X_*|\le C_3H',
\]
consider the corresponding lists $f((|n|^2-X')/H')$, and similarly
for a second fixed test. On each dyadic block $H'\asymp H$, use
one enlarged shell about $X_*$, common heights on that shell, and
\[
 W=R/H,\qquad U\asymp \sqrt H/W.
\]
The exact error, including all sharp interval cuts, $|t_0|\le KU$
and $U'\in[U,2U]$, has simultaneous shear $L^2$ bound
$O_\epsilon(R^{1/2+\epsilon})$ over all these tests and blocks.
There is consequently a set of shears of measure at least $3/4$
paying this bound simultaneously, after increasing its constant.
The set can depend on $X_*$.
\end{corollary}

\begin{proof}
The shifts of the shell center in squared radius and the supports
of the fixed tests fit in a common shell of squared width $C_4H$
on each block. Increase its fixed shell constant and then choose
$C_0>C_4+1$ for the common heights. Choose endpoint blocks by
clipping at $\sqrt R$ and $R$, so that $H$ can remain in
$[\sqrt R,R]$. Thus $1\le W=R/H\le H$, and the origin budget is
$HW R^\epsilon=R^{1+\epsilon}$.

As functions of squared radius, the translated and rescaled fixed
tests have uniform supremum and total variation. Two partial
summations in the first two orders of Lemma~\ref{lem:dyadic},
followed by the third-order argument just given, prove the bound
uniformly on each block. There are $O(\log(2R))$ blocks. The square
of their maximum is at most the sum of their squared maxima, so
this adds only another logarithmic factor. Reduce the internal
exponent to obtain the stated bound. Chebyshev's inequality gives
the measure assertion. The diagonal is exact on every block with
its specified common heights.
\end{proof}

At $HW\le R$, the origin error scale in these results is at most
$R^{1/2+\epsilon}$. The comparison does not estimate the diagonal:
for $b_n=f((|n|^2-R^2)/H)$ and $c_n=1$ on the full shell, the
constant coefficient is exactly the signed sum of those $f$ values.

%% file: sections/finite.tex
\section{One finite averaging denominator at the origin}\label{sec:finite}

A continuous shear average separates all distinct sites. Averaging
over a grid of denominator $q$ can instead identify sites congruent
modulo $q$. At the origin the radial average eliminates all these
coincidences except those of exactly equal squared length. We choose
$q$ by minimizing the number of such pairs, before seeing any
coefficients or common site phases. Thus the same grid works even
for coefficients chosen in response to it.

\begin{proposition}\label{prop:finite}
Let $z=0$, $\sqrt R\le H\le R$, and let $R$ be sufficiently large.
Put $Q=\max(2,H/\sqrt R)$. There is an integer $q\in[Q,2Q)$ such
that the following statements hold for every $\epsilon>0$.
For arbitrary bounded complex lists $b,c$, arbitrary common phases
$|\omega_n|=1$, and any $t_0\in\R$, define
\begin{align*}
 U_q&=4\sqrt{C_0+C}\frac{\sqrt H}{q},\\
 \mathcal F_b(a,u)&=\sum_{n\in\A}\omega_nb_n e(a\cdot n/q)
                         \sin(2\pi(t_0+U_qu)t_n),\\
 [\mathcal F_b,\mathcal F_c]
   &=\frac2{q^2}\sum_{a\in(\Z/q\Z)^2}
           \int_\R w(u)\mathcal F_b(a,u)
                            \overline{\mathcal F_c(a,u)}\dd u.
\end{align*}
Then
\begin{equation}\label{eq:finiteerror}
 [\mathcal F_b,\mathcal F_c]
   =\sum_{n\in\A}b_n\overline{c_n}
      +O_{C,C_0,w,\epsilon}
          (\|b\|_\infty\|c\|_\infty R^{1/2+\epsilon}).
\end{equation}
The same $q$ works if the lists and phases are chosen after $q$.
Moreover, for every integer $J>2CH/q$, set
\[
 A_b(a,j)=\sum_{n\in\A}\omega_nb_n
       e\left(\frac{a\cdot n}{q}
               +\frac{j(|n|^2-R^2)}{qJ}\right),\qquad 0\le j<J.
\]
There is the exact identity
\begin{equation}\label{eq:finiteidentity}
 \frac1{q^2J}\sum_{a,j}A_b(a,j)\overline{A_c(a,j)}
       =[\mathcal F_b,\mathcal F_c].
\end{equation}
One can choose $J\asymp_C\sqrt R$, and
$U_q\asymp_{C,C_0}\sqrt{R/H}$.
\end{proposition}

\begin{proof}
For each integer $q$ in the indicated dyad, let
\[
 \mathcal A_q=\#\{(n,m)\in\A^2:n\ne m, n\equiv m\pmod q,
                                      \ |n|^2=|m|^2\}.
\]
There are $O_{C,\epsilon}(HR^\epsilon)$ distinct-site equal-label
pairs before imposing a congruence, by summing $r_2(j)^2$ over
$O_C(H)$ integer labels. For each such pair, any qualifying $q$
divides at least one nonzero coordinate of $n-m$, of size $O_C(R)$.
The divisor bound therefore gives
\[
 \sum_{q\in[Q,2Q)\cap\Z}\mathcal A_q
       \ll_{C,\epsilon}HR^\epsilon.
\]
Take a $q$ minimizing this integer count, with a deterministic rule
to break ties. There are $\gg Q$ choices, and $H/Q\le\sqrt R$,
so
\begin{equation}\label{eq:aliases}
 \mathcal A_q\ll_{C,\epsilon}R^{1/2+\epsilon}.
\end{equation}
The minimizing choice does not use $\epsilon$, lists, or phases;
the estimate holds for that choice with every fixed $\epsilon$.
No primality or condition on the real number $R^2$ modulo $q$
is required.

Finite orthogonality in $a$ restricts the sine-product expansion
to $n\equiv m\pmod q$. The sum-frequency term vanishes for large
$R$, since $U_q\sqrt H\asymp H/q\asymp\sqrt R$. If the squared
lengths differ, their difference is a nonzero multiple of $q$, so
\[
 |t_n-t_m|\ge\frac q{2\sqrt{(C_0+C)H}},\qquad
 |U_q(t_n-t_m)|\ge2.
\]
This kills the difference-frequency term as well. If the lengths
are equal, that multiplier is exactly one, for every $t_0$.
Consequently
\begin{equation}\label{eq:aliasexact}
 [\mathcal F_b,\mathcal F_c]
 =\sum_{\substack{n,m\in\A\\n\equiv m\ (q)\\|n|^2=|m|^2}}
                 \omega_n\overline{\omega_m}b_n\overline{c_m}.
\end{equation}
The diagonal gives the sum in \eqref{eq:finiteerror}; the remaining
terms are bounded by \eqref{eq:aliases} times the two supremum
norms. This proves the asserted uniformity after $q$ is chosen.

For the finite radial average, the shear congruence first forces
$d=|n|^2-|m|^2$ to be divisible by $q$. The average over $j$
is then the ordinary character average for the integer $d/q$
modulo $J$. But $|d|\le2CH<qJ$, so it is nonzero only when
$d=0$. The result is exactly \eqref{eq:aliasexact}. The real
shift $R^2$ cancels in the product, so integral $R^2$ is unnecessary.
Finally $q\asymp H/\sqrt R$ throughout $\sqrt R\le H\le R$;
taking an integer just above a fixed multiple of $H/q$ gives the
claims about $J$ and $U_q$.
\end{proof}

\subsection{A signed derivative identity}
The finite statistic retains signs. For example, let $g$ be a fixed
real smooth function supported inside $(-C,C)$, put
$v_n=(|n|^2-R^2)/H$, and take $c_n=g(v_n)$, $b_n=v_nc_n$.
Extending the finite formula for $A_c(a,j)$ to real $j$, direct
differentiation gives
\begin{equation}\label{eq:derivative}
 A_b(a,j)=\frac{qJ}{2\pi iH}\,\partial_j A_c(a,j).
\end{equation}
For the choice $J\asymp H/q$ the prefactor has bounded size.
More generally, let $f\in C_c^\infty((-C,C))$ be real and odd,
and choose a real $g\in C_c^\infty((-C,C))$ equal to one on
$\supp f$. The quotient $f(v)/v$ extends smoothly at zero. Setting
$b_n=v_ng(v_n)$ and $c_n=f(v_n)/v_n$ using that extension gives
$b_n\overline{c_n}=f(v_n)$. For a complex odd test, use instead
$c_n=\overline{f(v_n)/v_n}$.
Thus an appropriate mixed derivative
statistic represents the original signed diagonal. Its size is
not bounded merely by \eqref{eq:finiteerror}.

%% file: sections/poisson.tex
\section{A smooth shell count, including sectors}\label{sec:poisson}

The lower bounds need many sites in an interval where the given
signed test has one strict sign. A smooth count supplies them without
assuming a pointwise estimate for the sharp circle discrepancy.

\begin{lemma}\label{lem:poisson}
Let $g\in C_c^\infty((-C,C))$ and let $\psi$ be a fixed smooth
function on the unit circle, regarded as a $2\pi$-periodic angular
function. Uniformly for $1\le H\le R$ and sufficiently large $R$,
\begin{equation}\label{eq:poisson}
 \sum_{n\in\Z^2}g\left(\frac{|n|^2-R^2}{H}\right)\psi(\arg n)
  =\frac H2\int_\R g(v)\dd v\int_0^{2\pi}\psi(\theta)\dd\theta
       +O_{g,\psi,C}\left(\frac R{\sqrt H}\right).
\end{equation}
The summand vanishes near $n=0$, so its angular value there is immaterial.
\end{lemma}

\begin{proof}
Apply Poisson summation to the smooth compactly supported function
\[
 G(x)=g((|x|^2-R^2)/H)\psi(\arg x).
\]
Its zero Fourier coefficient is the displayed main term, because
$r\dd r=(H/2)\dd v$ in polar coordinates. For a nonzero dual vector
$k=|k|u_\alpha$, its transform is
\begin{equation}\label{eq:polartransform}
 \widehat G(k)=\frac H2\int g(v)
       \int_0^{2\pi}\psi(\theta)
       e\bigl(-|k|\sqrt{R^2+Hv}\cos(\theta-\alpha)\bigr)
                          \dd\theta\dd v.
\end{equation}
We claim that, for every fixed $A>0$,
\begin{equation}\label{eq:fourierdecay}
 |\widehat G(k)|\ll_{g,\psi,C,A}
       H(R|k|)^{-1/2}\left(1+\frac{H|k|}{R}\right)^{-A}.
\end{equation}

Here are details of the stationary estimate and its uniformity.
Write $\lambda=|k|\sqrt{R^2+Hv}\asymp R|k|$. There are two
angular stationary points, at $\theta=\alpha$ and
$\theta=\alpha+\pi$. Near the first, the signed coordinate
$u=2\sin((\theta-\alpha)/2)$ gives
$\cos(\theta-\alpha)=1-u^2/2$. Near the other, the analogous
coordinate gives the opposite quadratic phase. Smooth cutoffs
reduce the two pieces to a factor $e(\pm\lambda)$ times
\[
 \int a_\alpha(u)e(\mp\lambda u^2/2)\dd u,
\]
with compactly supported amplitudes having uniformly bounded fixed
smooth norms as $\alpha$ varies. Away from these points, repeated
angular integration by parts gives $O_M(\lambda^{-M})$ for any
fixed $M$.

For completeness, Fourier inversion and the Gaussian integral give
\[
 \int a(u)e(\lambda u^2/2)\dd u
 =\lambda^{-1/2}e(1/8)
           \int\widehat a(\xi)e(-\xi^2/(2\lambda))\dd\xi
 \qquad(\lambda>0).
\]
One may insert positive Gaussian damping first and then pass to
the limit; the amplitude transform is Schwartz. Expanding the
last exponential to any prescribed finite order gives a stationary
expansion with a remainder bounded by a corresponding integrable
moment of $\widehat a$. The negative quadratic phase is its
conjugate version. Taking, for example, $2A+3$ terms yields two
phases $e(\pm |k|\sqrt{R^2+Hv})$ with leading amplitude
$O((R|k|)^{-1/2})$, and an absolute remainder sufficiently small
for \eqref{eq:fourierdecay}.

Each fixed derivative in $v$ of the amplitudes has the same
$O((R|k|)^{-1/2})$ bound: differentiation of their powers of
$\lambda$ brings the factor $H/(R^2+Hv)=O_C(H/R^2)$, and the
angular amplitudes are independent of $v$. The radial phase has
first derivative comparable to $H|k|/R$, while its higher
derivatives divided by the first are uniformly bounded. If
$H|k|/R>1$, integrate by parts $A$ times in $v$ on the stationary
terms. The compact support of $g$ removes endpoint terms. Their
bound is exactly \eqref{eq:fourierdecay}. The stationary remainder
and the nonstationary angular part are bounded absolutely, choosing
the angular expansion order large enough; this suffices because
$H|k|/R\ll R|k|$. If $H|k|/R\le1$, use the absolute stationary
bound. These arguments also prove uniformity in the dual direction,
since rotation only translates the fixed smooth function $\psi$.

There are $O(K^2)$ dual vectors in a dyadic annulus $|k|\asymp K$.
Summing \eqref{eq:fourierdecay} with $A>2$ costs
\[
 \ll H R^{-1/2}\sum_{K\text{ dyadic}\ge1}
             K^{3/2}(1+HK/R)^{-A}
 \ll \frac R{\sqrt H}.
\]
The series is absolutely convergent, and Poisson proves
\eqref{eq:poisson}.
\end{proof}

\begin{corollary}\label{cor:signsites}
Fix $\eta>0$, a nonempty open interval $I_0\subset(-C,C)$ and a
nonempty open angular sector. If $R^{2/3+\eta}\le H\le R$, then
there are $\gg H$ sites with $(|n|^2-R^2)/H\in I_0$ and direction
in that sector. The constants may depend on the interval, sector
and $\eta$.
\end{corollary}

\begin{proof}
Choose smooth nonnegative minorants $g,\psi$, each at most one,
with positive integrals and supported in the indicated interval
and sector. The error in \eqref{eq:poisson}, divided by $H$, is
$O(R/H^{3/2})=O(R^{-3\eta/2})$. The weighted count is therefore
at least a positive constant times $H$ and is at most the number
of the desired sites.
\end{proof}

Taking $g=|b|^2$ and $\psi=1$ gives the useful normalization
\begin{equation}\label{eq:mass}
 \sum_n\left|b\left(\frac{|n|^2-R^2}{H}\right)\right|^2
       =\pi H\int|b(v)|^2\dd v+O_b(R/\sqrt H).
\end{equation}
For any two nonzero fixed tests in $C_c^\infty((-C,C))$, in the range
$H\ge R^{2/3+\eta}$, Proposition~\ref{prop:finite} and
\eqref{eq:mass} show that each separate positive average
$[\mathcal F_b,\mathcal F_b]$ has order $H$, uniformly in its common
site phases and vertical center. The error $R^{1/2+\epsilon}$ is
$o(H)$ for sufficiently small fixed $\epsilon$. Cauchy--Schwarz
applied only to these separate averages therefore gives a bound
of order $H$ for the mixed statistic. This calculation says
nothing about whether the signed mixed statistic itself is large.

%% file: sections/lower.tex
\section{Lower bounds for the actual signed error}\label{sec:lower}

For this section set $z=0$, take full intervals $I=J=\R$, and use
\[
 b_n=f\left(\frac{|n|^2-R^2}{H}\right),\qquad c_n=1,
\]
with no additional site phases. Let $f$ be a fixed continuous real
function on $[-C,C]$, bounded in modulus by one, and nonzero on
some interior interval. This includes a fixed nonzero smooth
mean-zero test supported in $(-C,C)$. Write
\[
 \mathcal V(C_0,t_0)=\|E_{b,1}(\cdot;\R,\R)\|_2^2,
\]
where $U$ and the heights have their values in \eqref{eq:heights}.

\begin{theorem}\label{thm:lower}
Fix $\eta>0$ and suppose
\begin{equation}\label{eq:lowerrange}
 R^{131/208+\eta}\le H\le R,\qquad 1\le W\le H.
\end{equation}
For sufficiently large $R$ the following hold.
\begin{enumerate}[label=(\roman*)]
\item There are $C_0\in[C+2,C+3]$ and $t_0\in\R$ for which
\begin{equation}\label{eq:existlower}
 \mathcal V(C_0,t_0)\gg_{C,w,f,\eta}HW.
\end{equation}
No bound on the location of this $t_0$ is asserted.
\item For every fixed $C_0>C+1$ and $K>0$, there are positive
constants $c_C,c'_C$, depending only on $C$, such that if
\begin{equation}\label{eq:smallalternatives}
 H\le c_C R\qquad\text{or}\qquad W\le c'_C R,
\end{equation}
then
\begin{equation}\label{eq:simultaneouslower}
 \inf_{|t_0|\le KU}\mathcal V(C_0,t_0)
       \gg_{C,C_0,w,f,\eta,K}HW.
\end{equation}
When $C$ is sufficiently small, one may take $c_C=1$.
\end{enumerate}
\end{theorem}

\subsection{Pairs in one sign interval}
Replacing $f$ by $-f$ does not change $\mathcal V$, so choose a
closed interval inside $(-C,C)$ on which $f\ge a_0>0$.
Write $[\alpha,\beta]$ for this interval. Huxley's disk discrepancy
estimate~\cite{Huxley} is $O_\epsilon(R^{131/208+\epsilon})$ for
a disk of radius comparable to $R$. Subtracting the counts at squared
radii $R^2+\alpha H$ and $R^2+\beta H$ gives
$\pi(\beta-\alpha)H+O_\epsilon(R^{131/208+\epsilon})$ sites in the
half-open sign interval. With $\epsilon<\eta$ this is $\gg H$.
This argument does not count sites in a prescribed angular sector.
Partition the interval of squared lengths into
$O(H/(cW))$ bins of length at most $cW$, with $c>0$ a sufficiently
small fixed constant. Cauchy--Schwarz gives
\begin{equation}\label{eq:manypairs}
 \sum_B\#\{n\text{ in bin }B\}^2\gg_c HW
\end{equation}
ordered same-bin pairs, including repeated sites and ties in squared
length. In the rotation argument below we keep all of them.

For these pairs the normalized height difference
is small by \eqref{eq:gapnormalization}. Since $\widehat w(0)=1$,
choosing $c$ small ensures that the Fourier factor is positive
and bounded below. In part (i), this choice is uniform for
$C_0\in[C+2,C+3]$. In part (ii), take $c$ smaller, depending on
the fixed $C_0,w,K$, so that every selected pair satisfies
\begin{equation}\label{eq:cospositive}
 |U(t_n-t_m)|\le\frac1{10(1+K)},\qquad
 \widehat w(U(t_n-t_m))\ge\frac12.
\end{equation}
It then has
\[
 \cos(2\pi t_0(t_n-t_m))\ge\cos(\pi/5)>0
       \quad\text{for every }|t_0|\le KU.
\]
The same set of pairs works for that whole interval of centers.
What remains is to justify that unselected pairs cannot cancel
the selected contribution in a common shear coefficient.

\subsection{Averaging over the vertical center}
First consider part (i) for $W\ge R^\eta$. The number of ordered
equal-length pairs is $O_{C,\epsilon}(HR^\epsilon)$ by the divisor
bound and the $O_C(H)$ possible integer labels. Taking
$0<\epsilon<\eta$, we may therefore discard these pairs here and
still retain $\gg HW$ distinct-label pairs. Let $a<b$ range over the finitely many
unordered distinct squared labels occurring in the shell. The
functions
\[
 \Delta_{a,b}(Y)=\sqrt{Y-a}-\sqrt{Y-b}
\]
are positive and real analytic for $Y$ above all labels. Distinct
unordered pairs give distinct functions. Indeed, their first two
nonzero terms at infinity are
\[
 \frac{b-a}{2\sqrt Y}
   +\frac{(b-a)(a+b)}{8Y^{3/2}},
\]
which determine both $b-a$ and $a+b$. The coincidence set of any
two such analytic functions is discrete. Choose
$Y=R^2+C_0H$, with $C_0$ in the stated compact interval, outside
all those finite coincidence sets. The absolute nonzero height
differences are then distinct for distinct unordered label pairs.

For each $k\ne0$, group its Fourier coefficient $A_k(t_0)$ by
these absolute differences. It is a finite sum of cosines, together
with a possible constant term from equal labels. The mean square
in $t_0\in[0,T]$, as $T\to\infty$, is the square of that constant
plus one half of the squared coefficient of each nonzero cosine
frequency. This follows by integrating products of distinct
cosines; no convergence issue arises for the finite sum.

A group containing a selected pair has only its same two squared
labels. Both values of $f$ have the same positive lower bound,
and the even Fourier cutoff is positive by the choice of bins.
Thus its total coefficient is at least a fixed positive constant
times its selected multiplicity. Squaring dominates that
multiplicity. Parseval, followed by summation over $k\ne0$, shows
that the limiting time mean of $\mathcal V(C_0,t_0)$ is
$\gg HW$ by \eqref{eq:manypairs}. Some $t_0$ attains this order,
which proves \eqref{eq:existlower}. This argument controls neither
its location nor the error at every other vertical center.

\subsection{Excluding aliases when the shell is narrow}
We next prove the first alternative in part (ii). Start with the
same-bin pairs above. For each pair, one of the four right-angle
rotations of its second site makes the absolute principal angle
between the two sites lie in $[\pi/4,3\pi/4]$. Norms, bins and
values of $f$ are preserved. The resulting map has at most four
preimages, so it retains $\gg HW$ pairs. The two sites after
rotation are distinct even if the original pair was diagonal;
their squared lengths need not be distinct.
Their sums and differences both have size comparable to $R$:
\begin{equation}\label{eq:separatedpair}
 |n-m|\gg R,\qquad |n+m|\gg R.
\end{equation}
The constants are fixed, since $|n|,|m|=R+O_C(H/R)$.

Fix such a pair and $k=n-m$. Any competing pair
$(n',n'-k)$ in its Fourier coefficient with nonzero multiplier
has the same shell restrictions. Use $p,v$ from \eqref{eq:pv},
now with $z=0$. Since
\[
 p+v=2n-k=n+m,
\]
one of $p,v$ has length $\gg R$. Their components parallel to $k$
are $O(CH/R)$, using the actual shell width for the two radial
differences. The long vector therefore has perpendicular component
$\gg R$. Equation~\eqref{eq:pvprod} forces the perpendicular
component of the other vector to be $O(CH/R)$ as well. Hence
\begin{equation}\label{eq:shortinteger}
 \min(|p|,|v|)\ll CH/R.
\end{equation}
The constants can be chosen uniformly for $C\le1$, once $R$ is
large. If $CH/R$ is sufficiently small, this short integer vector
must vanish. Thus
\begin{equation}\label{eq:twoaliases}
 n'=n\qquad\text{or}\qquad n'=k-n=-m.
\end{equation}
The second possibility has the swapped-length antipodal pair
$(-m,-n)$. Both possibilities use the same two labels, and both
preserve the sign of the selected contribution.

Choose $c_C$ small enough to ensure this conclusion. For sufficiently
small $C$, the condition holds for every $H\le R$, so $c_C=1$ is
available. By \eqref{eq:cospositive}, for every $|t_0|\le KU$ the
entire coefficient at a selected $k$ is positive and bounded below
by a fixed constant times the selected multiplicity. Its square
dominates that multiplicity. Summing and applying Parseval proves
\eqref{eq:simultaneouslower} in this alternative.

\subsection{Excluding aliases when the gap is narrow}
For arbitrary fixed $C$ and the whole range $H\le R$,
\eqref{eq:shortinteger} places the short vector in a fixed disk
of radius $L(C)$. There are only finitely many nonzero integer
vectors $r$ in that disk. Let $J$ denote rotation by a right angle.
Choose a unit vector $e_0$ such that
\[
 (e_0-Je_0)\cdot r\ne0
      \quad(0<|r|\le L(C),\ r\in\Z^2).
\]
Only finitely many directions are excluded. If the list is empty,
choose any $e_0$.

We may assume $H>c_CR$, since the opposite range is already covered
by the preceding alternative. In particular $H\ge R^{2/3+1/6}$ for
sufficiently large $R$. Before forming pairs, restrict the site count
to a sufficiently small fixed sector about $e_0$.
Corollary~\ref{cor:signsites} now gives $\gg H$ sites there. Make same-bin pairs within that sector
and rotate the second member by $J$. The map is injective on
ordered pairs, preserves both labels, and produces
$\gg HW$ distinct-site pairs satisfying \eqref{eq:separatedpair}.
Moreover, their $k/R$ lie close to $e_0-Je_0$. Shrinking the sector
if necessary gives a fixed $c_1(C)>0$ such that
\begin{equation}\label{eq:directionavoidance}
 |k\cdot r|\ge c_1(C)R
       \quad(0<|r|\le L(C),\ r\in\Z^2)
\end{equation}
for all those selected pairs and sufficiently large $R$.

Consider any competing pair with the same $k$ and a surviving
multiplier, including pairs from outside the selected sector.
Let $d,d'$ be the two squared-label differences. The cutoff gives
$|d|,|d'|<W/2$, and therefore
\[
 k\cdot p=\frac{d+d'}2,\qquad
 k\cdot v=\frac{d-d'}2,
 \qquad |k\cdot p|,|k\cdot v|\le W.
\]
Its short vector is in the disk of radius $L(C)$ by the preceding
geometric argument. If $W\le c'_CR$ with $c'_C<c_1(C)$,
\eqref{eq:directionavoidance} rules out every nonzero vector in
that disk. The only possibilities are again \eqref{eq:twoaliases}.
This check uses the surviving cutoff on the competitor itself,
not merely its membership in the shell.

Both aliases have the same unordered pair of labels. Their Fourier
cutoff is even, their cosine is even, and both values of $f$ have
the same strict sign. Equation~\eqref{eq:cospositive} thus supplies
the coefficient lower bound simultaneously for every
$|t_0|\le KU$. Summing its square proves the second alternative
in \eqref{eq:simultaneouslower}. Equal labels cause no exception:
both possible aliases then have that label and multiplier one.
Finally, for $W<R^\eta$ in the nonempty parameter range we have
$\eta\le1-131/208<1$, hence $W\le c'_CR$ for large $R$. Part (ii) with
$C_0=C+2$, $K=1$, $t_0=0$ proves (i) on this remaining range.

\subsection{Exact ties at the endpoint}
At the origin and $1\le W\le2$ the strict cutoff $|d|<W/2$
retains only equal squared labels. The whole error, for arbitrary
fixed coefficient lists, is then independent of $t_0$; the signed
lower bound in part (ii) in fact holds for every real $t_0$ there.
There is also a simpler check for positive lists. Take $W=1$,
$b_n=c_n=1$
on the full origin-centered shell and $H\ge R^{131/208+\eta}$.
Since squared labels are integers, the multiplier support in
\eqref{eq:gapnormalization} retains only equal labels, with multiplier
one, independently of $t_0$. Every nonzero shear coefficient is then
a nonnegative integer count. Its square dominates its count, and
the antipodal pairs $(n,-n)$ contribute at least $|\A|$ in total.
The disk count above gives $|\A|\gg H$. Hence
\[
 \|E_{1,1}(\cdot;\R,\R)\|_2^2\gg H
\]
for every $t_0$, matching the upper norm scale $\sqrt H$ up to
subpowers. The origin is absent for large $R$, so these pairs
are genuinely off the diagonal.

All lower bounds in this section are for the nonconstant spectrum
of the observation. They imply no sign or size for its constant
coefficient. In the regimes of \eqref{eq:simultaneouslower}, a
uniform second-moment bound for bounded vertical translations
cannot replace the order $\sqrt{HW}$ by a smaller power. The
existential lower in \eqref{eq:existlower} does not preclude a
better separately chosen vertical center elsewhere.

%% file: references.bib
@article{BBZ,
 author = {Bourgain, Jean and Burq, Nicolas and Zworski, Maciej},
 title = {Control for {Schr{\"o}dinger} operators on 2-tori: rough potentials},
 journal = {Journal of the European Mathematical Society},
 volume = {15},
 number = {5},
 year = {2013},
 pages = {1597--1628},
 note = {\doi{10.4171/JEMS/399}}
}

@article{DG,
 author = {Demeter, Ciprian and Germain, Pierre},
 title = {{$L^2$} to {$L^p$} bounds for spectral projectors on the {Euclidean} two-dimensional torus},
 journal = {Proceedings of the Edinburgh Mathematical Society},
 volume = {67},
 number = {2},
 year = {2024},
 pages = {431--459},
 note = {\doi{10.1017/S0013091524000099}; \arxiv{2306.14286v2}}
}

@article{KU,
 author = {Kurlberg, P{\"a}r and Uebersch{\"a}r, Henrik},
 title = {Non-{Gaussian} waves in {{\v S}eba}'s billiard},
 journal = {Int. Math. Res. Not. IMRN},
 volume = {2023},
 number = {2},
 year = {2023},
 pages = {932--955},
 note = {\doi{10.1093/imrn/rnab289}; \arxiv{1909.03536v2}}
}

@article{Zygmund, author={Zygmund, A.}, title={On {Fourier} coefficients and transforms of functions of two variables}, journal={Studia Mathematica}, volume={50}, number={2}, pages={189--201}, year={1974}, note={\doi{10.4064/sm-50-2-189-201}}}

@article{Pezzi, author={Pezzi, Daniel}, title={Sharp spectral projection estimates for the torus at {$p=2(n+1)/(n-1)$}}, journal={Journal of Geometric Analysis}, volume={35}, number={1}, year={2025}, pages={Article~10}, note={ \doi{10.1007/s12220-024-01839-8}; \arxiv{2405.02746v2}}}

@article{CGG, author={Colzani, Leonardo and Gariboldi, Bianca and Gigante, Giacomo}, title={Variance of lattice point counting in thin annuli}, journal={Journal of Geometric Analysis}, volume={31}, pages={8903--8924}, year={2021}, note={\doi{10.1007/s12220-020-00479-y}}}

@article{Cooke,author={Cooke, Roger},title={A {Cantor--Lebesgue} theorem in two dimensions},
 journal={Proceedings of the American Mathematical Society},volume={30},year={1971},pages={547--550},note={\doi{10.1090/S0002-9939-1971-0282134-X}}}

@article{GRM,author={Germain, Pierre and Rydin Myerson, Simon L.},title={Bounds for spectral projectors on tori},
 journal={Forum of Mathematics, Sigma},volume={10},year={2022},pages={Article~e24},note={ \doi{10.1017/fms.2022.18}}}

@article{CLM,author={Cheng, Zheming and Lebowitz, Joel L. and Major, P\'{e}ter},title={On the number of lattice points between two enlarged and randomly shifted copies of an oval},journal={Probability Theory and Related Fields},volume={100},year={1994},pages={253--268},note={\doi{10.1007/BF01199268}}}

@article{Moricz,author={M{\'o}ricz, Ferenc}, title={Moment inequalities for the maximum of partial sums of random fields},journal={Acta Scientiarum Mathematicarum (Szeged)},volume={39},number={3--4},year={1977},pages={353--366},note={\url{https://acta.bibl.u-szeged.hu/14646/}}}

@article{Huxley,author={Huxley, M. N.},title={Exponential sums and lattice points {III}},
 journal={Proceedings of the London Mathematical Society},series={3},
 volume={87},number={3},year={2003},pages={591--609},note={\doi{10.1112/S0024611503014485}}}

@misc{DLMF, author={{National Institute of Standards and Technology}},
 title={{NIST} Digital Library of Mathematical Functions},
 note={Bessel integral and large-argument expansion,
 \href{https://dlmf.nist.gov/10.9.E1}{(10.9.1)} and
 \href{https://dlmf.nist.gov/10.17.E3}{(10.17.3)}}}

@article{Henriot,author={Henriot, Kevin},title={Nair--Tenenbaum bounds uniform with respect to the discriminant},
 journal={Mathematical Proceedings of the Cambridge Philosophical Society},volume={152},number={3},year={2012},pages={405--424},note={\doi{10.1017/S0305004111000752}}}

@article{HenriotErr,author={Henriot, Kevin},title={Nair--Tenenbaum uniform with respect to the discriminant---{E}rratum},
 journal={Mathematical Proceedings of the Cambridge Philosophical Society},volume={157},number={2},year={2014},pages={375--377},note={\doi{10.1017/S0305004114000280}}}
